\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[a4paper,textwidth=156mm,top=26mm,bottom=26mm,headheight=15pt,headsep=6mm,footskip=13mm]{geometry}
\usepackage{array,enumitem,xcolor,fancyhdr,needspace}
\definecolor{ink}{HTML}{193450}
\definecolor{link}{HTML}{085864}
\usepackage[unicode,colorlinks,linkcolor=link,citecolor=link,urlcolor=link,bookmarksnumbered]{hyperref}
\usepackage{bookmark}
\hypersetup{pdftitle={Schur positivity of LLT and Macdonald cumulants},pdfauthor={},
pdfsubject={Symmetric functions, graded representations and the partition lattice},
pdfkeywords={LLT polynomials, Macdonald polynomials, cumulants, splines, Schur positivity}}
\setlist{itemsep=2pt,topsep=4pt,parsep=1pt}
\fancypagestyle{main}{%
\fancyhf{}\fancyhead[L]{\small\sffamily\color{ink}Schur positivity of LLT and Macdonald cumulants}%
\fancyhead[R]{\small\sffamily\color{ink}\thepage}}
\allowdisplaybreaks[2]
\numberwithin{equation}{section}
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{rem}[thm]{Remark}
\newcommand{\Alt}{\operatorname{Alt}}
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}
\newcommand{\N}{\mathbb N}

\newcommand{\bnu}{\boldsymbol\nu}
\newcommand{\fS}{\mathfrak S}
\newcommand{\Frob}{\operatorname{Frob}_q}

\newcommand{\inv}{\operatorname{inv}}
\newcommand{\maj}{\operatorname{maj}}

\newcommand{\calM}{\mathcal M}
\newcommand{\one}{\widehat 1}
\newcommand{\zero}{\widehat 0}
\newcommand{\Ht}{\widetilde H}
\newcommand{\id}{\mathrm{id}}

\newcommand{\Mac}{\mathrm{Mac}}
\newcommand{\col}{\operatorname{col}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\Ch}{\operatorname{ch}}
\begin{document}
\thispagestyle{empty}
\vspace*{2.5mm}
\begin{center}
{\LARGE\bfseries\color{ink} Schur positivity of LLT and Macdonald cumulants\par}
\end{center}
\medskip
\begin{abstract}
We prove Schur positivity of LLT cumulants for arbitrary colored
tuples of skew diagrams and of Macdonald cumulants for arbitrary
partitions. These results establish conjectures of Do\l\k{e}ga
and Kowalski, and of Do\l\k{e}ga, respectively. In particular, for
two partitions $\lambda,\mu$ the symmetric function
\[
 \frac{\Ht_{\lambda+\mu}[X;q,t]
              -\Ht_\lambda[X;q,t]\,\Ht_\mu[X;q,t]}{q-1}
\]
has Schur coefficients in $\N[q,t]$. The Macdonald result allows
a separate variable for every possible labeled descent.

For LLT cumulants we construct a finite graded symmetric group
module. Each pair of diagrams admits an independent shift between
zero and its minimum inversion number.

We first interpolate polynomial splines on words, resolving a
double root by a calculation on three positions. Alternation within
columns and two successive specializations give free modules with
tableau bases. A complex on the partition lattice of the colors
realizes the cumulant in its top cohomology. We obtain integral
forms, compute the cohomology of cubes of shift changes, and
present the dual using only two-block cuts. An appendix proves
positivity for Young invariant dimensions directly by a
sign-reversing involution on integer matrices.
\end{abstract}
\medskip
{\small\noindent\textit{Keywords.}
LLT polynomials, Macdonald polynomials, cumulants, Schur positivity,
splines, partition lattices.\par
\par}
\medskip
{\small
\makeatletter
\renewcommand*\l@section{\addvspace{.29em}\@dottedtocline{1}{0em}{2.1em}}
\makeatother
\tableofcontents}
\newpage

% --- section intro
\section{Results and conventions}\label{s:intro}

The difficulty in higher-order Macdonald positivity is already
visible for two partitions. The modified Macdonald polynomial for
their componentwise sum and the product of the two individual
polynomials are both Schur positive. One has to subtract the
second from the first, divide by $q-1$, and prove positivity again.
For several partitions every way of grouping the inputs enters, with
a sign and a factorial. We realize these cancellations by the
differential of a graded complex.

Let $\N$ include zero. Fix $r\ge1$. For a family of symmetric
functions $F(B)$ indexed by
nonempty subsets of $[r]=\{1,\ldots,r\}$ put
\begin{equation}\label{e:cum}
 \kappa_r(F)=(q-1)^{1-r}\sum_{\pi\in\Pi_r}
        (-1)^{|\pi|-1}(|\pi|-1)!\prod_{B\in\pi}F(B),
\end{equation}
where $\Pi_r$ denotes set partitions, ordered with
the finer partition smaller. Write $\zero$ for
singletons and $\one$ for the one-block partition.

\begin{thm}\label{t:Mac}
Let $\lambda^1,\ldots,\lambda^r$ be partitions, and
let $\lambda^B$ denote their componentwise sum for
indices in $B$. For the modified Macdonald polynomials,
\[
      [s_\mu]\kappa_r\big(B\mapsto
                    \Ht_{\lambda^B}[X;q,t]\big)\in\N[q,t]
\]
for every partition $\mu$.
\end{thm}

This proves the higher-order Macdonald positivity conjecture of
Do\l\k{e}ga \cite[Conjecture 1.2]{D2}, see also
\cite[Conjecture 1.6]{D} and \cite[Conjecture 6]{DK}.
The two normalizations in the first two references are compared
in Section~\ref{s:mac}. We prove the LLT cumulant conjecture of
Do\l\k{e}ga and Kowalski \cite[Conjecture 7]{DK} in a form that
allows independent shifts. We then use the ribbon
decomposition of \cite[Theorem 10]{DK} with the HHL major index.
Our pairwise bound supplies the implication in \cite[Theorem 11]{DK}
directly for the required shifts.
We use the numbering of the journal version of \cite{DK}.

\subsection{Skew diagrams and pairwise shifts}

Take an ordered tuple $\bnu=(\nu^1,\ldots,\nu^k)$ of
nonempty skew diagrams with $n$ boxes altogether.
Use French coordinates, content $c=x-y$ in column $x$
and row $y$, rows counted from the bottom. The adjusted
content of a box $u\in\nu^i$ is $c(u)+i/(k+1)$.
An attack $u\to v$ means that the adjusted content
of $v$ exceeds that of $u$ by strictly less than one.
For $i<j$ this means an arrow from $i$ to $j$ at equal content,
or from $j$ to $i$ when the box in $i$ has content one higher.
Thus these offsets give the attacks of \cite[(1)]{DK}.
There are no attacks within one diagram.

A semistandard filling has positive integer entries
weakly increasing to the right and strictly increasing
upward. An inversion is an attack in strict decrease.
Write $\inv_{ij}(T)$ for the number of inversions between
diagrams $i$ and $j$, and $\inv(T)$ for the total.
Choose a surjection $\col:[k]\to[r]$. On a subtuple
keep the induced order, which retains its attacks.
For each $i<j$ choose an integer
\begin{equation}\label{e:shift}
     0\le b_{ij}\le m_{ij},\qquad
      m_{ij}=\min_{T\text{ on }(\nu^i,\nu^j)}\inv(T).
\end{equation}
For a nonempty color set $B$ put
\begin{equation}\label{e:F}
      F_b(B)=\sum_T q^{\sum_{i<j}(\inv_{ij}(T)-b_{ij})}X^T .
\end{equation}
Use only the diagrams with colors in $B$ throughout
the sum. Here $T$ ranges over semistandard fillings,
and $X^T$ denotes the product of the variables indexed
by all their entries.

\begin{thm}\label{t:llt}
For every choice in \eqref{e:shift}, $\kappa_r(F_b)$
is the graded Frobenius characteristic of a finite-dimensional
nonnegatively graded $\C\fS_n$-module. In particular
$[s_\mu]\kappa_r(F_b)\in\N[q]$ for every $\mu$.
\end{thm}

Taking $b=0$ gives unshifted LLT polynomials.
At $b_{ij}=m_{ij}$ each input is divided by
$q^{\min\inv}$ on its own subtuple, giving the cospin
normalization of \cite[(2)]{DK}. The fact that the minima add over
diagram pairs follows from Lemma~\ref{l:path}.
In Section~\ref{s:mac} we treat the Macdonald shifts
as well. Empty components may be deleted. If a color
is thereby lost the cumulant is zero for $r>1$ by
the cancellation at the end of Section~\ref{s:mac}.

All identities can be read on an arbitrary finite alphabet, using
the same representation for all alphabet sizes. Specializing the last
letter to zero discards precisely the fillings using that letter.
Compatibility survives division by $(q-1)^{r-1}$ by cancellation.
Thus the polynomial identities prove the symmetric function statements.

\subsection{Relation to earlier work}

For $r=1$ the classical positivity results are due to Haiman
\cite[Theorem 3.2]{Ha} and to Grojnowski and Haiman
\cite[Corollary 6.9 and Proposition 6.17]{GH}. For recent work on
combinatorial formulas for individual polynomials see
\cite{GGQZ,JJL,Haw}. For higher orders, Do\l\k{e}ga proved polynomiality
and gave a formula involving graph inversion polynomials
\cite{D,D2}. Do\l\k{e}ga and Kowalski developed the corresponding
graph expansions and proved several special cases for LLT cumulants
\cite{DK}. Kowalski obtained spanning-tree formulas for unicellular
tuples corresponding to complete graphs and melting lollipops
\cite{K1,K2}. For vertical strips, Alexandersson and Dai
\cite[Corollary 7.2]{AD} refine the elementary expansion after the
substitution $q\mapsto q+1$ using flip classes.
For single-row Macdonald inputs, Haglund and
Tewari give an explicit positive expansion into vertical-strip
LLT polynomials \cite[Corollary 1.4]{HT}. Our construction concerns
general shapes. It realizes each Schur coefficient as a graded
multiplicity. We do not give a tableau rule for these multiplicities.

\subsection{Three parts of the construction}

A spline on permutations assigns a polynomial to each
permutation, with divisibility conditions on certain pairs.
The character formula for unit interval graphs comes from
twins of regular semisimple Hessenberg varieties \cite{MS,KL}.
Our proof starts by extending arbitrary partial splines on words.
It gives integral lifts and leads to the following construction.
\begin{enumerate}
 \item A common filtration by words works for all graphs
       that occur. Splitting diagrams into columns gives
       such graphs. Alternating within columns, dividing
       by internal factors and identifying the column
       variables of each diagram leaves precisely the
       semistandard words as leading entries.
 \item Forgetting attacks between different blocks of a
       color partition gives inclusions. We divide these
       maps by products of differences. A determinant on
       the semistandard rows ensures divisibility in the
       target module itself.
 \item A complex over chains of partitions implements
       the alternating sum in \eqref{e:cum}. The complex
       contracts away from the origin, and its length is
       exactly the number of remaining polynomial variables.
       Top cohomology accounts for the sign and the
       denominator in \eqref{e:cum}.
\end{enumerate}
The word filtration need not be invariant under
$\fS_n$. We use it to prove freeness and compute
invariants. The representations are formed on the
original modules and complexes.

In Sections~\ref{s:integral} and~\ref{s:cut} we prove
that the construction gives integral lattices, that
increasing a shift gives an equivariant quotient with a
kernel for merged colors, and that the dual has a
presentation involving only bipartitions. Its filtration
has pieces given by polynomial rings modulo products of
differences across graph cuts.

% --- section splines
\section{A common filtration on splines}\label{s:spline}

\subsection{Young coefficients}
Let $V$ be a finite-dimensional representation of $\fS_n$ over a
field of characteristic zero. For a weak composition $\mu$ of $n$ let
$\fS_\mu$ permute consecutive blocks of sizes $\mu_i$, allowing empty
blocks. In $l$ letters write
\begin{equation}\label{e:young}
 \Ch_l V=\sum_{\mu_1+\cdots+\mu_l=n}
                   \dim V^{\fS_\mu}\, X_1^{\mu_1}\cdots X_l^{\mu_l}.
\end{equation}
The subgroups for rearranged blocks are conjugate, and appending a zero
part does not change the subgroup. These are therefore the specializations
of a symmetric function $\Ch V$. Over $\C$ this is the ordinary
Frobenius characteristic. Indeed in
$n!^{-1}\sum_{g\in\fS_n}\operatorname{tr}(g\mid V)p_{\lambda(g)}$,
with $p_{\lambda(g)}$ the power-sum product of the cycle lengths,
the coefficient of $X^\mu$ counts fixed words of content $\mu$ inside
the sum. Interchanging the word and group sums averages the trace over
a word stabilizer, giving \eqref{e:young}. Use
$\Frob V=\sum_d q^d\Ch V_d$ for a graded representation with finite
dimensional pieces. The usual Frobenius theorem gives Schur positivity.
Appendix~\ref{s:determinant} supplies a direct proof from
\eqref{e:young}.

\subsection{Splines on positions}
Let $R=K[t_1,\ldots,t_n]$, with each variable of degree one.
Here $K$ can be $\Z$ or any field. For a graph $\Gamma$ on $[n]$ put
$\alpha_{ij}=t_i-t_j$ for $i<j$ and
\[
  M(\Gamma)=\{f:\fS_n\longrightarrow R:
         f(w)-f(w(i\,j))\in(\alpha_{ij})
                    \text{ for }\{i,j\}\in E(\Gamma)\}.
\]
The transpositions on the right act on positions.
The left action $(\sigma f)(w)=f(\sigma^{-1}w)$ fixes $R$ pointwise.

We use the following local condition. For $i<j<k$,
\begin{equation}\label{e:triangle}
       ik\in E,\quad \{ij,jk\}\cap E\ne\varnothing
       \quad\Longrightarrow\quad ij,jk\in E ,
\end{equation}
where $E=E(\Gamma)$ and $ij$ denotes an unordered edge.
It holds for a unit interval graph in its given order, where $ik\in E$
alone forces both shorter edges. It also holds for a disjoint union of
such graphs on interleaved subsets. Put
\[
 G_\Gamma=\sum_{w:[n]\to\Z_{>0}}q^{\inv_\Gamma(w)}X^w,
 \qquad
 \inv_\Gamma(w)=\#\{ij\in E:i<j,\ w(i)>w(j)\}.
\]

\begin{prop}[Spline character]\label{p:input}
Under \eqref{e:triangle} the module $M(\Gamma)$ is free over $R$.
In characteristic zero,
\begin{equation}\label{e:input}
              \Frob M(\Gamma)=G_\Gamma/(1-q)^n .
\end{equation}
\end{prop}

For unit interval graphs the character formula is known from
work on regular semisimple Hessenberg varieties and their twins
\cite[(1.3)]{MS}, \cite[Corollary 7.9(2)]{PS},
\cite[Theorem 5.4]{KL}. In the given order
the Hessenberg function sends $i$ to its largest neighbor on the right,
or to $i$ if there is none. The GKM description and action in
\cite[Theorem 3.3, Proposition 3.4, Definition 3.7]{KL} give the
congruences and the left action above. Passing from equivariant
cohomology to the quotient by the variables removes the free polynomial
factor. Ascents and inversions give the same symmetric function by
reversal of a finite alphabet. We need control over individual
evaluations simultaneously for several graphs. The proof below
constructs these lifts directly.

\subsection{Extending a word at a time}

Over any of our rings, invariants under the left Young subgroup
identify with functions satisfying the same congruences on words of
content $\mu$. Indeed, replace the values in successive blocks of
sizes $\mu_i$ by the letter $i$. The fibers are exactly the left
orbits, and right multiplication exchanges positions.

Order these words lexicographically. A partial spline on an initial
segment satisfies every congruence for which both words are present.
For a word $w$ put
\begin{equation}\label{e:eval}
 d_\Gamma(w)=
     \prod_{\substack{ij\in E,\ i<j\\ w(i)>w(j)}}\alpha_{ij}.
\end{equation}

\begin{lem}[Extension]\label{l:diag}
Under \eqref{e:triangle}, every partial spline on words earlier
than $w$ extends to $w$. The possible values at $w$ differ from a
fixed one by the ideal $d_\Gamma(w)R$. In particular there is a
homogeneous spline of degree $\inv_\Gamma(w)$ on all words with
value $d_\Gamma(w)$ at $w$ and zero at earlier words.
\end{lem}

Only inversion edges give a different, earlier word. For any two
extensions, their difference at $w$ is divisible by each such
$\alpha_{ij}$, hence by the product since these are nonassociate
primes. Conversely one can add any multiple of the product at $w$.
It remains to prove existence. The interpolation below needs at most
a double root.

% --- section reduce
\begin{proof}[Proof of Lemma~\ref{l:diag}]
Write $s_{ij}=(i\,j)$. Process the inversion edges $ab$, $a<b$,
in increasing lexicographic order of $(b,a)$. Suppose $q_0\in R$
already matches the required residues on earlier edges in this list,
starting with $q_0=0$. Write $F(v)=f(v)-q_0$ for words $v<w$, and
let $P$ be the product of the differences for the processed edges.
For the next edge $ab$ write $\rho:R\to R/(\alpha_{ab})$,
identifying $t_b$ with $t_a$. We claim
\begin{equation}\label{e:fit}
                \rho(P)\ \mid\ \rho(F(ws_{ab})).
\end{equation}
Then lift the quotient to $y\in R$ and replace $q_0$ by $q_0+Py$.
This preserves all previous congruences and solves the next.

Each processed edge $ij$ has $j<b$ or $j=b$ and $i<a$.
Thus every factor of $\rho(P)$ is still an ordered difference of
distinct variables. Two factors can coincide only for the edges
$ia,ib$ with $i<a$. Indeed, an earlier edge ending at $b$ starts strictly before $a$.
No other pair of distinct factors can acquire a common prime.

\smallskip
\noindent\emph{One factor.}
For an earlier edge $ij$, $F(ws_{ij})$ is a multiple of $\alpha_{ij}$.
We connect $ws_{ij}$ to $ws_{ab}$ through earlier words using edges
whose differences belong to $(\alpha_{ij},\alpha_{ab})$. This gives
the required divisibility by $\rho(\alpha_{ij})$.
For disjoint edges use $ws_{ij}s_{ab}$ as intermediate word.
For incident edges rename the positions $i<j<k$ and
write $x,y,z$ for their original letters. The following are paths
of triples of letters, with other positions unchanged.
\[
\begin{array}{ccl}
 \text{old, new}& \text{conditions}&\text{path}\\[2pt]
 ij,ik & x>y,\ x>z & yxz\ \to\ yzx\ \to\ zyx\\
 ik,jk & x>z,\ y>z & zyx\ \to\ zxy\ \to\ xzy\\
 ij,jk & x>y>z & yxz\ \to\ yzx\ \to\ zyx\ \to\ zxy\ \to\ xzy .
\end{array}
\]
The first two rows use \eqref{e:triangle}. In the third row the
edge $ik$ need not be present. Each displayed word is earlier than
$xyz$, and every step exchanges adjacent positions in the triple.
The first two rows allow equality of the two letters whose order
is unspecified.

\smallskip
\noindent\emph{A double factor.}
Now $i<j<k$, the new edge is $jk$, and both $ij,ik$ are processed.
All three are inversions, so $x>y>z$. Use $F$ also for the values
at the five earlier triples above, and set
\[
 H=F(yxz)+F(xzy)+F(zyx)-F(yzx)-F(zxy).
\]
The earlier edge congruences give
\[
 H\equiv F(yxz)\pmod{\alpha_{ij}},\qquad
 H\equiv F(zyx)\pmod{\alpha_{ik}},\qquad
 H\equiv F(xzy)\pmod{\alpha_{jk}}.
\]
Indeed, after removing the indicated term, the other four pair off
by the corresponding transposition. The first two residues vanish,
so $\alpha_{ij}\alpha_{ik}$ divides $H$. Setting $t_k=t_j$ proves
divisibility of $\rho(F(xzy))$ by $(t_i-t_j)^2$. This accounts for the
full multiplicity in \eqref{e:fit}.

The factors for distinct contracted edges are nonassociate primes
in the quotient polynomial ring, proving \eqref{e:fit}. After all
edges have been processed $q_0$ supplies the desired extension. For
the last assertion start with zero on the earlier words, prescribe
$d_\Gamma(w)$ at $w$, and extend to the remaining words in succession.
Take the homogeneous component of the prescribed degree, since
all congruence ideals are homogeneous.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{p:input}]
Choose a lift as in Lemma~\ref{l:diag} at each word of a fixed
content. Successively subtract multiples of these lifts in word order.
The leading ideal calculation guarantees that each multiple is
polynomial. This gives a homogeneous basis by triangularity.
The content $(1,\ldots,1)$ gives freeness on permutations. For
arbitrary content, summing the basis degrees and including the
polynomial factor gives the coefficient in \eqref{e:input}
by \eqref{e:young}.
\end{proof}

\begin{rem}
The local condition is necessary for extension on all word contents.
Suppose $ik$ is present and just one of $ij,jk$ is present.
Take the triple $211$ if $ij$ is present, and $221$ otherwise,
and fix all other letters. The two earlier neighbors obtained by
the two edges cannot be joined inside the earlier words using just
these edges. Assign the product of all edge differences outside
this triple (including edges meeting it at one vertex) to one
earlier neighbor and zero everywhere else below the chosen word.
This is a partial spline. Identifying the three variables leaves
the product nonzero, contradicting simultaneous extension.
\end{rem}

% --- section columns
\section{Separating the columns}\label{s:cols}

List the nonempty columns of $\bnu$ first by diagram
index, and within each diagram from \emph{right to left}.
If there are $p$ columns altogether, replace the offset
of every box in the $i$th column in this list by
$i/(p+1)$, leaving its integer content unchanged.
Use increasing order of these new positions to number
the boxes by $1,\ldots,n$. All positions are distinct.
We use capital letters $A,B$ for individual columns
when discussing this order.

For $\pi\in\Pi_r$ define $\Gamma_\pi$ as follows.
Two positions are joined if their distance is less
than one and the colors of their diagrams belong
to the same block of $\pi$. An external edge joins
different diagrams and is precisely a retained original
attack. The new internal edges are between different
columns of the same diagram. They will be removed
by normalization.

Each of the following graphs satisfies \eqref{e:triangle}.
Within a single block it suffices to check that every nontrivial
subinterval of an edge with both endpoints in that block is an edge.
\begin{enumerate}
 \item The graph $\Gamma_\pi$ itself.
 \item $\Gamma_\pi+v$ for any one vertical adjacency
       $v$ of the original diagrams. This has distance
       exactly one, and all proper subintervals between
       boxes in that block are edges.
 \item $\Gamma_\pi-h$ for any one horizontal adjacency
       $h$. Indeed the two columns are consecutive in
       the offset list, the right one first. Thus the
       distance is $1-1/(p+1)$, the largest possible
       distance of an edge. No edge in that block
       properly contains this interval.
\end{enumerate}
Only one edge at a time will be changed.

\subsection{The paths on two columns}

For two distinct columns $A,B$ with the edges of
$\Gamma_\pi$ between them retained, consider just those
edges, ignoring all other boxes. Define
\begin{equation}\label{e:mAB}
      m(A,B)=\sum_P \left\lfloor\frac{|P|-1}{2}\right\rfloor,
\end{equation}
where $P$ runs through the connected components on the
two columns and $|P|$ counts vertices. This number is
computed for the pair with edges present, independently
of $\pi$.

\begin{lem}\label{l:path}
The components are paths, including single vertices.
Every column-strict filling has at least $m(A,B)$
inversions on the pair. The bounds for
all pairs are attained simultaneously by a semistandard
filling of the original diagrams. In particular
\begin{equation}\label{e:min}
       m_{ij}=\sum_{A\subset\nu^i,\, B\subset\nu^j}m(A,B),
\end{equation}
and minima on any subtuple add over diagram pairs.
\end{lem}
\begin{proof}
Each column occupies an interval of integer contents.
If $A$ has smaller offset than $B$, the edges occur
between consecutive occupied slots of
\[
            \ldots,A_c,B_c,A_{c+1},B_{c+1},\ldots
\]
with a missing slot breaking the path. Within a path
the vertex two steps later is the box immediately
below in the same column. Thus every two consecutive
edges include a strict decrease, proving the lower bound.

In every column put $1$ in the bottom box and increase
by one at each step up. This is semistandard since the
bottom row indices of nonempty columns of a skew diagram
are weakly decreasing to the right. In any path of
$N\ge2$ vertices, the penultimate vertex must be the
bottom box of its column, since otherwise the path
would continue. Its value is one and the last value
is at least one. Reading back by two steps adds one
to the value. Hence the strict decreases are on the
edges with initial indices $N-2,N-4,\ldots$ down to
a positive index. This gives exactly \eqref{e:mAB}.
All attacks between different diagrams are unchanged
by the offset replacement, proving \eqref{e:min}
and the asserted additivity.
\end{proof}

\begin{lem}\label{l:hdel}
Within one diagram, every semistandard filling has
exactly $m(A,B)$ inversions between any two distinct
columns. Deleting one horizontal adjacency leaves
the sum in \eqref{e:mAB} unchanged on its pair.
\end{lem}
\begin{proof}
Let $A$ be the left column, $B$ the right one at
horizontal distance $h>0$. Denote boxes now by row
indices. The edges in increasing order of position
are of the following two kinds.
\[
          A_y\longrightarrow B_{y+h-1},
        \qquad
          B_{y+h-1}\longrightarrow A_{y-1}.
\]
A second-kind edge is flanked by two first-kind
edges. Indeed, if $B_{y+h-1}$ and $A_{y-1}$ exist,
then $A_y$ and $B_{y+h-2}$ exist by the weak decrease
of both top and bottom row indices from left to right.
Each nontrivial path consequently has an even number
of vertices, with the two kinds alternating starting
and ending with the first kind.

In a semistandard filling the first kind is weakly
increasing. The second is strictly decreasing because
the box on the right is also strictly higher. These
comparisons follow by moving right and then up inside
the diagram, using the same endpoint inequalities.
This proves the first claim. An actual horizontal
adjacency is of the first kind with $h=1$, so deleting
it splits a path with $2s$ vertices into two odd paths,
say of sizes $2a+1,2b+1$. The old contribution was
$s-1=a+b$, exactly the new sum.
\end{proof}

% --- section paths
\section{A divisibility lemma on paths}\label{s:path}

Let $R_{\rm col}=\C[u_A:A\text{ a column}]$.
Write $s_{\rm col}$ for the substitution $t_i=u_A$
for every position $i$ in column $A$.
For a function on permutations define
\[
     (\Alt f)(w)=\sum_{\tau\in\prod_A\fS_A}
                   \operatorname{sgn}(\tau) f(w\tau),
\]
where $\fS_A$ permutes the positions in $A$ on the
right. The variables are untouched. This operation
commutes with the left $\fS_n$-action. It is defined
on the ambient function space. We do not require
alternation to preserve the spline congruences.

\begin{lem}\label{l:pathdiv}
Suppose that among specified positions in two columns
$A,B$ the congruences satisfied by $f$ include the
edges of a disjoint union of paths alternating
between $A$ and $B$. Then all coordinates of
$s_{\rm col}\Alt f$ are divisible by
\[
      (u_A-u_B)^{\sum_P\lfloor (|P|-1)/2\rfloor}.
\]
\end{lem}
\begin{proof}
The differences $t_i-t_j$ of the path edges are
linearly independent, as one sees by removing leaves.
Complete them to linear coordinates on the space of
the $t_i$. Expand $f$ as a polynomial in those
coordinates with coefficients that are functions
on permutations.

For a fixed monomial, retain every path edge whose
difference does not occur in the monomial. The coefficient
function is invariant under the right transposition
of each retained edge, by looking modulo that difference.
It is therefore invariant under all permutations in
each remaining connected component. If such a component
has at least three vertices, two belong to the same
column. Their transposition kills the coefficient
under $\Alt$. Thus a surviving monomial must cut
each original path into pieces of size at most two.
A path on $N$ vertices needs at least
$\lceil N/2\rceil-1=\lfloor(N-1)/2\rfloor$ cuts.
After substitution each occurring edge difference is
$\pm(u_A-u_B)$. Adding the required counts over the
paths proves the lemma.
\end{proof}

Let
\[
  D_{\rm int}=\prod_{\substack{A<B\\\text{same diagram}}}
                    (u_A-u_B)^{m(A,B)},
\]
with columns ordered by their offsets. The lemma gives
divisibility by $D_{\rm int}$ for every spline on
$\Gamma_\pi$. Indeed different unordered column
pairs give nonassociate primes in $R_{\rm col}$.
The same divisibility holds for $\Gamma_\pi-h$
for any one horizontal adjacency by Lemma~\ref{l:hdel}.

Let $S=\C[z_1,\ldots,z_k]$ and let $s_{\rm diag}$ send
$u_A$ to $z_i$ for $A$ in diagram $i$. We have now
defined a polynomial map on splines, linear over $R$
with the indicated scalar substitutions,
\begin{equation}\label{e:rho}
    \Psi(f)=s_{\rm diag}\left(
               D_{\rm int}^{-1}s_{\rm col}\Alt f\right)
                   \in\operatorname{Map}(\fS_n,S).
\end{equation}
It lowers degree by $\deg D_{\rm int}$. It is crucial
to divide after the first substitution and before
the second. The formula is the same for every $\pi$.

There is also an external divisibility. For each pair
of diagrams $i<j$ whose colors lie in a common block
of $\pi$, the coordinates of $\Psi(f)$ are divisible
by $(z_i-z_j)^{m_{ij}}$. In fact, before the second
substitution, the factors for all column pairs
in distinct diagrams whose colors lie in a common block
of $\pi$ share no prime factor with $D_{\rm int}$ or with
one another, so their full product divides the quotient. Now
apply \eqref{e:min}.

% --- section image
\section{A free module indexed by tableaux}\label{s:image}

Put $L_\pi=\Psi(M(\Gamma_\pi))$. This is a graded
$\fS_n$-stable $S$-submodule because the two scalar
substitutions are surjective. Here we use that each diagram is
nonempty. We retain every permutation row in the ambient module,
including those that are invalid as tableaux. For a word $w$ write
$\inv_{ij}(w)$ for its inversion number on the original
attacks between the two diagrams. A word is valid if
it gives a semistandard filling of the original tuple.

\begin{thm}\label{t:image}
For every weak composition $\mu$, the invariants
$L_\pi^{\fS_\mu}$ have a free $S$-basis indexed by
valid words of content $\mu$. On the rows given by
these words, in lexicographic order, one can take a
triangular basis with diagonal entries up to sign
\begin{equation}\label{e:good}
          d_\pi(w)=\prod_{\substack{i<j\\
                       \col(i),\col(j)\ \mathrm{together\ in}\ \pi}}
                           (z_i-z_j)^{\inv_{ij}(w)}.
\end{equation}
In particular $L_\pi$ itself is free, with
\begin{equation}\label{e:L}
             \Frob L_\pi=
             \frac{\prod_{B\in\pi} F_0(B)}{(1-q)^k}.
\end{equation}
\end{thm}
\begin{proof}
Taking invariants commutes with the image in
\eqref{e:rho} by averaging. Thus we may work with
functions on words of content $\mu$ throughout.
Use Lemma~\ref{l:diag} and choose homogeneous
triangular generators for the source. We show
that at \emph{each invalid word} one can choose
a generator mapping to zero.

If a column inequality fails, let $v$ be an offending
vertical adjacency with positions $i<j$. The earlier
box is above, so $w(i)\le w(j)$. Choose a leading
generator at $w$ for the graph $\Gamma_\pi+v$ and
include it in the original module. The added edge
is a noninversion, so \eqref{e:eval} is unchanged.
Its congruence becomes equality after $s_{\rm col}$.
Alternating within the column gives zero by pairing
terms differing by that transposition. Thus the
generator has zero image.

If a row inequality fails, choose an offending
horizontal adjacency $h=\{i,j\}$ with $i<j$.
Now $w(i)>w(j)$. Take a leading generator for
$\Gamma_\pi-h$ and multiply by $\alpha_{ij}$.
This imposes the missing congruence and gives
precisely the required leading product for $\Gamma_\pi$.
By the deletion assertion after Lemma~\ref{l:pathdiv},
the generator \emph{before} multiplication already
admits division by $D_{\rm int}$ after specialization
and alternation. The extra factor $u_A-u_B$ between
the two columns of the same diagram is therefore
still present and becomes zero under $s_{\rm diag}$.
This proves the claim in all invalid cases.

For a valid word $w$ choose any leading generator.
Each column has distinct entries in strictly decreasing
order in the word, so $w$ is the unique largest
word in its column orbit and the stabilizer is trivial.
At any earlier valid row, all words reached by column
permutations are earlier than $w$. Thus the entry
there is still zero after alternation. At $w$ itself
only the identity contributes. Its value before the
scalar operations is exactly $d_{\Gamma_\pi}(w)$.
After $s_{\rm col}$ its internal factors are
$\pm D_{\rm int}$ by Lemma~\ref{l:hdel}. Division
and $s_{\rm diag}$ leave \eqref{e:good}, which is
nonzero. This argument does not prescribe values on
invalid rows.

All choices of source generators made above can be used together.
They span by successive subtraction of leading entries. Their images at valid
words span over $S$, and triangularity on the valid
rows proves independence. This proves the basis
assertion, including the full module by taking
$\mu=(1^n)$. Finally the degrees in \eqref{e:good}
give the coefficient of $X^\mu$ in the right hand
side of \eqref{e:L}, after division by $(1-q)^k$
for the free variables. The invariant formula for
Frobenius characteristics proves \eqref{e:L}.
\end{proof}

% --- section division
\section{Normalized restriction maps}\label{s:division}

For $\pi\in\Pi_r$ write
\[
       B_\pi=\prod_{\substack{i<j\\
              \col(i),\col(j)\ \mathrm{together\ in}\ \pi}}
                         (z_i-z_j)^{b_{ij}}.
\]
By the external divisibility from Section~\ref{s:path},
$\calM_\pi=B_\pi^{-1}L_\pi$ still consists of
polynomial-valued functions. It is free and satisfies
\begin{equation}\label{e:shifted}
               \Frob\calM_\pi=
        \frac{\prod_{B\in\pi}F_b(B)}{(1-q)^k}.
\end{equation}
For $\sigma\le\pi$, forgetting edges gives
$M(\Gamma_\pi)\subseteq M(\Gamma_\sigma)$, so
$L_\pi\subseteq L_\sigma$. The next lemma checks
that this inclusion survives division by different
factors in the two modules.

\begin{lem}\label{l:division}
For $\sigma\le\pi$ one has
$\calM_\pi\subseteq\calM_\sigma$ as graded submodules
of $\operatorname{Map}(\fS_n,S)$. In the ordered bases
from Theorem~\ref{t:image} divided by their respective
factors, the inclusion has triangular matrix with
diagonal entries, up to signs,
\begin{equation}\label{e:matrix}
        \prod_{(i,j)\in D_{\pi\sigma}}
                      (z_i-z_j)^{\inv_{ij}(w)-b_{ij}},
\end{equation}
where $D_{\pi\sigma}$ consists of pairs $i<j$ whose
colors are together in $\pi$ and separated in $\sigma$.
\end{lem}
\begin{proof}
Put $P=B_\pi/B_\sigma$. Take $v\in L_\pi$ and write
it in the basis of $L_\sigma$ indexed by valid
permutations. Its vector of polynomial entries
is divisible by $P$ in the ambient function space.
To see this in the target basis, restrict to the
valid rows. The square matrix of that basis has
determinant $\pm\prod_w d_\sigma(w)$ over those rows.
Its prime factors come only from pairs together in $\sigma$.
Those of $P$ come only from pairs separated in $\sigma$.
Multiplying by the adjugate shows that each basis coefficient of $v$
times the determinant is divisible by $P$. Unique factorization
therefore gives divisibility of each coefficient by $P$ itself. Thus
$L_\pi\subseteq P L_\sigma$, proving the claim.

Taking Young invariants of the inclusions is legitimate since
the divisors are fixed scalars. Triangularity and the diagonal
formula follow by comparing leading entries on the valid rows,
for permutations or for words of a fixed content.
All exponents in \eqref{e:matrix} are nonnegative
by \eqref{e:shift}. The inclusions commute with the
left action and compose as ordinary inclusions.
\end{proof}

The determinant argument is made over $S$, with a
variable per diagram. Distinct factors here can
become equal, or even zero, after the later
specialization to a variable per color. We will
specialize the maps on the free modules.
We make no assumption that the embeddings into the ambient function
space remain injective.

% --- section poset
\section{An exactness criterion over partitions}\label{s:poset}

Here we give a general criterion independent of the
tableau construction. It avoids any assumptions of
exactness under a nonflat change of variables.

Let $A=K[y_1,\ldots,y_s]$, $s=r-1$, $y_r=0$, with
variables of degree one and $K$ any commutative ring.
Suppose $N_\pi$ are finite graded free $A$-modules
indexed by $\pi\in\Pi_r$, with degree-zero maps
$u_{\pi\sigma}:N_\pi\to N_\sigma$ for $\sigma\le\pi$,
including identities and satisfying composition.
For a two-block partition $\eta$ put
\[
      P_\eta=\prod_{i<j\text{ separated by }\eta}(y_i-y_j).
\]
Use the following condition, where $\wedge$ denotes
common refinement.
\begin{quote}
For every two-block $\eta$ and every $\pi$, the map
$u_{\pi,\pi\wedge\eta}$ is an isomorphism after inverting
$P_\eta$.
\end{quote}
Thus we only test those separations that come from
one cut.

Form the cochain complex
\begin{equation}\label{e:chain}
       C^i=\bigoplus_{\pi_0<\cdots<\pi_i=\one}N_{\pi_0},
                   \qquad 0\le i\le r-1 .
\end{equation}
Extend cochains by zero to weak chains with repetitions
or with last term not equal to $\one$. Use
\begin{equation}\label{e:diff}
 (dc)(\pi_0,\ldots,\pi_{i+1})
    =u_{\pi_1\pi_0}c(\pi_1,\ldots,\pi_{i+1})
       +\sum_{j=1}^{i+1}(-1)^j
                     c(\pi_0,\ldots,\widehat{\pi_j},\ldots,\pi_{i+1}).
\end{equation}
This is the relative cochain complex for chains ending
at the top, with coefficients at the first element.
The composition rule gives $d^2=0$. The formula
respects the zero conventions by cancellation.

\begin{thm}\label{t:criterion}
Under the condition above $C^\bullet$ has cohomology
only in degree $r-1$, where it is finitely generated over $K$.
If $K=\C$ and a finite group acts compatibly and fixes
the variables, and $N_\pi$ has graded character
$f_\pi/(1-q)^{r-1}$,
then top cohomology has graded character
\begin{equation}\label{e:general}
      \frac{1}{(q-1)^{r-1}}\sum_{\pi\in\Pi_r}
                  (-1)^{|\pi|-1}(|\pi|-1)!\, f_\pi.
\end{equation}
\end{thm}
\begin{proof}
Fix a cut $\eta$ and put $m(\pi)=\pi\wedge\eta$.
Then $m$ is monotone, $m(\pi)\le\pi$ and
$m(\one)=\eta<\one$. Over $A[1/P_\eta]$ a contracting
homotopy is
\begin{align*}
 (Tc)(\pi_0,\ldots,\pi_{i-1})
   =u_{\pi_0,m(\pi_0)}^{-1}
           \sum_{j=0}^{i-1}(-1)^j c\big(&m(\pi_0),\ldots,m(\pi_j),\\
                                       &\pi_j,\ldots,\pi_{i-1}\big).
\end{align*}
Indeed, on expanding $dT+Td$ the faces outside
the two entries $m(\pi_j),\pi_j$ cancel by the
alternating signs and naturality. The remaining
sum telescopes to the original cochain minus its
pullback along $m$, transported by
$u_{\pi_0,m(\pi_0)}^{-1}$. This last term is zero
by the endpoint convention. The formula also holds
in degree zero, with $T=0$ there.

Hence a power of $P_\eta$ kills all cohomology. Indeed
there are only finitely many matrices in the homotopy,
so we may clear denominators in its identity. The
common annihilator $I$ of the cohomology thus contains
a product of differences across each cut. Every
prime containing $I$ contains all the $y_i$. Otherwise
cut the colors into those for which $y_i$ belongs to
the prime (including $r$) and the others. None of
the cross differences lies in the prime, a contradiction.
Thus for each $i$ a power of $y_i$ lies in $I$.

Here is an elementary exactness argument also valid
over nonfields. Let $C_k$ denote the complex with its
first $k$ variables set to zero. In each term the
coordinates are independent indeterminates, so we
have exact sequences of complexes, ignoring grading,
\[
     0\longrightarrow C_k\xrightarrow{y_{k+1}}C_k
                \longrightarrow C_{k+1}\longrightarrow0
                       \qquad(0\le k<s).
\]
A scalar annihilating $H^*(C_k)$ has its square
annihilating $H^*(C_{k+1})$, by the long exact sequence.
Consequently powers of the remaining variables annihilate
cohomology at every stage. Now prove by descending
induction on $k$ that $H^i(C_k)=0$ for $i<s-k$.
This is vacuous for $k=s$. In that range of $i$ we
have $H^{i-1}(C_{k+1})=0$ by induction. Hence
$y_{k+1}$ acts injectively on $H^i(C_k)$. Since a
power acts as zero, $H^i(C_k)=0$ as desired.
The top group of $C_0$ is finitely generated over $A$
as a quotient of the last term. The annihilators just
proved make it finitely generated over $K$.

Take graded characters degree by degree. In the alternating sum, a module
$N_\pi$ occurs with the alternating sum over strict
chains from $\pi$ to $\one$, the M\"obius number of
this interval. To see the value, on $h$ blocks
these numbers have exponential generating function
$\log(1+x)$, since substitution of $e^x-1$ gives $x$
by the defining recurrence over set partitions. Indeed the
coefficient of $x^h/h!$ in the composition sums the interval numbers
over all partitions of $[h]$ and equals $[h=1]$.
The number is therefore $(-1)^{h-1}(h-1)!$.
Multiplying the alternating character by $(-1)^{r-1}$
gives \eqref{e:general}.
\end{proof}

% --- section proof
\section{Construction of the cumulant representation}\label{s:proof}

\begin{proof}[Proof of Theorem~\ref{t:llt}]
Make a single substitution in the normalized diagram of
Section~\ref{s:division} by taking
\begin{equation}\label{e:special}
      S\longrightarrow A,\qquad z_a\longmapsto y_{\col(a)},
  \qquad N_\pi=\calM_\pi\otimes_S A .
\end{equation}
Each module is free over $A$. The group fixes the
variables, and \eqref{e:shifted} gives
\[
                  \Frob N_\pi=
             \frac{\prod_{B\in\pi}F_b(B)}{(1-q)^{r-1}} .
\]
Indeed, average a graded linear section of
$\calM_\pi\to\calM_\pi/(z_1,\ldots,z_k)\calM_\pi$ over
$\fS_n$. Its image freely generates, by graded Nakayama and the
Hilbert series of the free module. Thus tensoring replaces only
the polynomial factor, and the same statement holds after taking
Young invariants.
This calculation uses no exactness of a specialized
complex.

The free bases remain bases of the tensor products.
Thus the triangular matrices of Lemma~\ref{l:division}
retain their diagonal formula after substitution.
For a two-block partition $\eta$ take
$\sigma=\pi\wedge\eta$ as in Section~\ref{s:poset}.
Every newly separated pair has colors on opposite sides
of the cut. Thus the products in \eqref{e:matrix} are
units over $A[1/P_\eta]$.
The map is an isomorphism there by the finite filtration.
Theorem~\ref{t:criterion} applies and gives exactly
\eqref{e:cum} as the characteristic of $H^{r-1}$.
This representation is nonnegatively graded since
every term of the complex is.
\end{proof}

For $r=2$ the construction is the cokernel of a
single map over $\C[y_1]$. On the filtration piece of a valid permutation the
graded map is, up to sign, multiplication by $y_1$
to the number of inversions between different colors
after the pairwise subtractions. Thus the factor
$(q^h-1)/(q-1)$ for such a count $h$ is a quotient
of a one-variable polynomial module. The higher
partition complex retains equivariance without
choosing a splitting indexed by the permutations.

% --- section mac
\section{Macdonald cumulants}\label{s:mac}

For $b_{ij}=m_{ij}$, Lemma~\ref{l:path} identifies
Theorem~\ref{t:llt} with the cospin-normalized result.
For the Macdonald application we use another choice
of exponents and only ribbon diagrams. A ribbon is a
connected skew shape without a $2$ by $2$ square.
It has one box on each of an interval of diagonals.

\subsection{The ribbon shift}

For $a<b$ let $b_{ab}$ count pairs $(x,z)$ with
$x$ in ribbon $a$ directly above a box $y$, and $z$
in ribbon $b$ of the same content as $x$.
The sum of these shifts is the statistic in
\cite[(4)]{DK}. In the original adjusted order we have
$x<z<y$. The pairs $(x,z)$ and $(z,y)$ are attacks.
Because $T(x)>T(y)$, at least one of them is an
inversion. Within this ribbon pair all such tests
use disjoint sets of attacks. Indeed an attack used
in the first position begins in ribbon $a$, one used
in the second begins in $b$, and either reconstructs
the test uniquely. Thus $b_{ab}\le m_{ab}$.
The rule is unchanged upon deletion of other ribbons,
so Theorem~\ref{t:llt} applies to the Macdonald shift.

\subsection{The filling statistic and the cumulant}

Use French coordinates for a partition $\lambda$. An ordinary filling
$T$ of its boxes is unrestricted. Read attacks from left to right in
the same row, and from an upper box to every box strictly to its left
one row below. Let $I(T)$ count strict decreases on these attacks.
A descent is a box $u$ with a box directly below it whose entry is
strictly smaller. Let $\operatorname{arm}(u)$ count boxes to its right in
the same row and $\operatorname{leg}(u)$ boxes above it in its column.
By the theorem of Haglund, Haiman and Loehr
\cite[(13)--(14), Theorem 2.2]{HHL},
\begin{equation}\label{e:hhl}
 \Ht_\lambda[X;q,t]=
 \sum_T q^{I(T)-\sum_{u\in\operatorname{Des}(T)}\operatorname{arm}(u)}
        t^{\sum_{u\in\operatorname{Des}(T)}(\operatorname{leg}(u)+1)}
        X^T.
\end{equation}

\begin{proof}[Proof of Theorem~\ref{t:Mac}]
We use the ribbon bijection \cite[Proposition 3.4]{HHL} and
the rearrangement of \cite[Theorem 10]{DK}. We spell out the
weights because of the two content conventions.
Take the columns of the partitions $\lambda^c$, colored
by $c$, sorted together in decreasing height, breaking
ties by color. Their union in this order is the diagram
for the componentwise sum. Restricting to a set of
colors gives the diagram for the corresponding partial
sum, with column order preserved.

For each column of height $h$ choose a ribbon
of $h$ boxes with bottom right box of content zero.
Its contents are $1-h,\ldots,0$. The box of
content $1-j$ corresponds to row $j$ in the column,
so the ribbon content in \cite{HHL} is $j=1-c(x)$.
Given an ordinary filling, take a step up exactly at a descent
and a step left otherwise. The resulting ribbon filling is
semistandard. Conversely, a vertical step forces a strict increase
on reading up the original column and a step to the left forces a
weak decrease. Thus the vertical steps record
exactly the descents of the ordinary filling. For
different columns the equal-content attacks have the same $j$
and go from left to right. A unit increase of content decreases
$j$ by one and is an attack precisely from a later to an earlier
column. These are exactly the attacks in \eqref{e:hhl}.

For a vertical step ending at $x$, row $j$ in a column of height
$h$, the contribution to the major index is
\begin{equation}\label{e:leg}
 h-j+1=h+c(x)=\#\{x'\text{ in this ribbon}:c(x')\le c(x)\}.
\end{equation}
In particular the count includes $x$ itself. A vertical ribbon
of size two has major index one. The strict inequality printed
in \cite[(6)]{DK} would give zero in this example. We use the
inclusive endpoint forced by \eqref{e:hhl} throughout. The arm counts exactly the later columns having a box
of this content. Thus the arm subtraction gives the shifts just
checked, computed afresh in each subtuple.

Thus the ribbon expansion takes one $F_{b(\Mac)}$
per tuple, multiplied by $t^{\maj(\bnu)}$. The major
statistic is additive over ribbons. For every set
partition $\pi$ the product of the Macdonald polynomials
for its blocks is a sum over the same full tuples, with
the same power of $t$ and the product of the $F_{b(\Mac)}$
on the restricted tuples. Inserting in \eqref{e:cum}
gives
\begin{equation}\label{e:ribs}
        \kappa_r(B\mapsto \Ht_{\lambda^B})
              =\sum_{\bnu}t^{\maj(\bnu)}
                            \kappa_r(F_{b(\Mac)}).
\end{equation}
Each summand is a graded character by
Theorem~\ref{t:llt}. This gives the claimed nonnegative
Schur coefficients in both variables. If an input
partition is empty and $r>1$, the cumulant is zero.
For a fixed partition of the other inputs into $j$
blocks, insertion into one of the $j$ blocks and insertion as a
singleton have total coefficient
$j(-1)^{j-1}(j-1)!+(-1)^j j!=0$, with unchanged product.
For $r=1$ the empty partition gives $1$.
\end{proof}

\Needspace{10\baselineskip}
\begin{cor}[Individual descents]\label{c:des}
Permanently label the columns in the common order, and
in the HHL filling sum for each block replace the
factor $t^{\maj}$ by
\[
       \prod_{(a,j)\in\operatorname{Des}}t_{a,j}.
\]
Here $(a,j)$ denotes a descent at row $j\ge2$ of
labeled column $a$, using the same variable on every
subtuple containing it. Keep the ordinary HHL
$q$-weight, including the arm subtraction for the
block under consideration. The cumulant is Schur
positive coefficientwise in $q$ and all $t_{a,j}$.
\end{cor}
\begin{proof}
A monomial in these variables fixes the vertical steps
in each ribbon, hence the entire tuple. Its coefficient
is exactly the corresponding shifted LLT cumulant,
or zero if the monomial is unavailable. The corresponding representation has an integral form by
Proposition~\ref{p:flat} below. The argument works for any ordered
list of column heights if one defines the input by the right hand
side of \eqref{e:hhl}, with the same rules for attacks and arms.
Here the columns are bottom aligned and the labels retain their
order on every sublist. No identification with a Macdonald
polynomial is needed for this extension.
\end{proof}

\subsection{The integral form normalization}

Put $n(\lambda)=\sum_{j\ge1}(j-1)\lambda_j$ and
$N=\sum_c n(\lambda^c)$. For the integral form $J_\lambda$,
the standard change of normalization \cite[(59)--(60)]{HHL} is
\[
      J_\lambda[X;q,t]=t^{n(\lambda)}
                           \Ht_\lambda[X(1-t);q,t^{-1}],
\]
where $X(1-t)$ denotes plethysm, so $p_j$ goes to $(1-t^j)p_j$.
If $K_\mu(q,t)$ denotes the coefficient in Theorem~\ref{t:Mac},
additivity of $n$ under componentwise sums gives
\begin{equation}\label{e:original}
 \kappa_r(B\mapsto J_{\lambda^B})=
        \sum_\mu t^N K_\mu(q,t^{-1})s_\mu[X(1-t)].
\end{equation}
In a column of height $h$ the maximum possible sum in
\eqref{e:leg} over descents is $\binom h2$. Summing over columns
gives $N$, by counting boxes below each box. Thus $\deg_t K_\mu\le N$
by \eqref{e:ribs}, since the ribbon cumulants have no $t$.
The coefficients in \eqref{e:original} therefore lie in $\N[q,t]$.
This proves the formulation in \cite[Conjecture 1.6]{D}, whose
unscaled cumulant has the additional factor $(q-1)^{r-1}$.

% --- section integral
\section{Integral forms and changes of shifts}\label{s:integral}

\subsection{An integral lattice}

\begin{prop}\label{p:flat}
The complex realizing Theorem~\ref{t:llt} can be defined
over $\Z$. Its only cohomology is in degree $s=r-1$.
It is a graded $\Z\fS_n$-module, free of finite rank over $\Z$.
Its formation commutes with change of coefficient ring.
\end{prop}
\begin{proof}
Use permutation splines and the integral lifts of
Lemma~\ref{l:diag}. The path differences of a forest
extend to integral linear coordinates by retaining
one variable per component. Cancellation in an alternating
sum works by pairing terms, also in characteristic two.
The column and diagram substitutions, and division
by the indicated products of primitive differences,
therefore work over $\Z$. The triangular basis proof for
permutations uses no averaging. The determinants in
Lemma~\ref{l:division} give the same divisibility over the
unique factorization domain $\Z[z_1,\ldots,z_k]$.

The integral spline generators reduce to generators over any
field. Their leading products still generate the same leading ideals
over that field. After projection the same is true on the valid rows.
Thus the bases and all restriction and action matrices reduce to
those for the construction over the field. In this assertion we
use all permutation rows and take no Young invariants. In particular
the integral matrices after \eqref{e:special} give a model of the
complex in Theorem~\ref{t:llt}.

For every commutative coefficient ring the base-changed matrices
still satisfy the cut condition, since their triangular diagonals
become units upon localization. Apply Theorem~\ref{t:criterion}.
To see freeness, take any nonzero integer $m$. Multiplication by $m$
is injective on the integral cochain terms. In the long exact
sequence for reduction modulo $m$, the kernel of $m$ on $H^s$
comes from $H^{s-1}$ of the reduced complex, which vanishes.
Thus $H^s$ is a finitely generated torsion-free abelian group.
As the cokernel of the last differential it commutes with scalar
extension. This also covers $s=0$, with zero incoming term.
Equivalently, in each polynomial degree the complex splits
over $\Z$ as a complex of abelian groups, since all images
and the final quotient are free. No equivariant splitting is needed.
\end{proof}

\subsection{One change of shift}

Write $U_b(\col)$ for this top cohomology.
A single change of shift between different colors gives
an exact sequence. This statement retains the symmetric
group action, including over $\Z$.

\begin{thm}\label{t:shift}
Let $a<d$ be two diagrams of different colors $i,j$.
Increase the shift on this pair by one, from $b$ to $b'$,
within \eqref{e:shift}. Write $\overline\col$ for the
coloring obtained by merging $i,j$ and retaining the
other colors. Then
\[
     0\longrightarrow U_{b'}(\overline\col)
       \longrightarrow U_b(\col)
       \longrightarrow U_{b'}(\col)\longrightarrow 0
\]
is a graded equivariant exact sequence of $A$-modules over $\Z$.
The first term is viewed as an $A$-module through
$A\to A/(y_i-y_j)$. The sequence stays exact after change of
coefficient ring.
\end{thm}
\begin{proof}
Before specializing the variables, include
$\calM_\pi^b\subseteq\calM_\pi^{b'}$ in the common space
of polynomial-valued functions. If $i,j$ are separated,
this is the identity. If they are together, it is
multiplication by $z_a-z_d$ in bases obtained by dividing
the same basis of $L_\pi$ by the two shift products. These maps commute with restriction.
They are still injective after color substitution,
since $y_i-y_j$ is a nonzero divisor. Their cokernel
is zero on separated partitions and is the new module
restricted to $y_i=y_j$ otherwise.

In the quotient complex only chains whose first
partition joins $i,j$ contribute. Every term of
such a chain still joins them. This is precisely the
partition complex for $\overline\col$ with shifts $b'$,
by applying the very same specialization to the
free modules and their maps. Choose the merged base
color if the original zero coordinate is involved.
The new complex has cohomology only in degree $s-1$,
so the connecting map and the map of top cohomology give the
claimed sequence. They are graded, $A$-linear and equivariant by
construction. The last term is free over $\Z$.
\end{proof}

If instead $i=j$, the normalized bases change in every partition
by the same factor. Multiplication by $z_a-z_d$ identifies the new
modules with the old ones, increasing degree by one and commuting
with all actions and restrictions. This identification specializes
as an isomorphism of regraded free modules. The \emph{inclusion} in
the other direction specializes to zero, since its matrix is
$(y_i-y_i)\id$.

It follows that iterated differences of cumulants are Schur
positive whenever the edges of change form a forest on the colors. Count one edge for each change, so
loops and parallel pairs are excluded from a forest.
In each step take the value before
the increase minus the value after it. The result is
the cumulant with those shifts increased and the
forest contracted. This follows by successive use of
Theorem~\ref{t:shift}, as each remaining edge still
joins different colors. For a multigraph of changes,
including loops, the answer is the contracted cumulant
with the increased shifts, multiplied by $(q-1)^\beta$,
where $\beta$ is the number of edges outside a spanning forest. Indeed first contract
a spanning forest, then each remaining change is
within a single color. In this case the old characteristic
is $q$ times the new, giving one factor of $q-1$.

\subsection{The whole cube of shifts}

There is a version before taking alternating characters.
Take a finite index set $E$ of unit increases. Pairs may repeat,
and the two diagrams may have the same color. Require the combined
shift to satisfy \eqref{e:shift}. Write $b+J$ for the shifts increased
on $J\subseteq E$, counting each index once. For the color
multigraph on all $r$ vertices, let $d$ be the size of a spanning
forest and $\beta=|E|-d$. Write $\col_E$ for contraction of all its
connected components. Use the cube cochain complex
\[
        Q^p=\bigoplus_{\substack{J\subseteq E\\ |J|=p}}
                                  U_{b+J}(\col).
\]
For $e\notin J$ the map adding $e$ is induced by the
same inclusion over separate diagram variables as in
Theorem~\ref{t:shift}. It is zero after specialization if
the colors already agree. Give it the sign
$(-1)^{|\{a\in J:a<e\}|}$ for a fixed edge order.
The maps commute before inserting signs.

\begin{thm}\label{t:cube}
With $M(t)_j=M_{j+t}$, a choice of spanning forest and edge
order gives a graded equivariant isomorphism
\[
       H^p(Q^\bullet)\simeq
         U_{b+E}(\col_E)(p-\beta)^{\oplus\binom{\beta}{p}} .
\]
In particular the cube for a forest augmented on the
left by the fully contracted module is exact over $\Z$.
\end{thm}
\begin{proof}
We may order the forest directions first. Swapping adjacent
directions changes the complex by a sign on exactly the vertices
containing both directions, as follows at once from the sign rule.
Take one forest direction first. Its two-term complexes
have cohomology only in degree zero, identified by
Theorem~\ref{t:shift} with the modules on the contracted
colors and with that shift increased. These identifications
are natural in all other directions. Indeed the maps
arise from commuting inclusions before specialization.
On the cokernel complex used in the proof of
Theorem~\ref{t:shift}, each of the other maps is the same
map restricted to the equality of the two coordinates.
The connecting morphisms are natural, even if this
restriction gives zero. Include the resulting complex
of kernels in the cube, ordering the forest edge first.
In the quotient complex the map between the two layers is an
isomorphism, with opposite signs on their internal differentials.
Its inverse back from the second layer contracts the quotient.
Thus the inclusion is a quasi-isomorphism.

Repeat until all forest edges have been contracted.
The $\beta$ remaining directions are loops and their
maps vanish. In degree $p$ each summand differs from
the fully increased module by exactly $\beta-p$ missing
increases within colors. It has the displayed shift,
by the regraded isomorphism for each loop. This gives one copy
per $p$-element subset of the remaining indices and zero for $p>\beta$.
\end{proof}

% --- section cut
\section{A presentation by cuts}\label{s:cut}

The dual of the representation has a short presentation.
It involves only the one-block module and its restrictions
to partitions with two blocks. Write $A=\Z[y_1,\ldots,
y_s]$, where $s=r-1$, $y_r=0$. For a finite free graded
$A$-module $P$, use $P^*=\Hom_A(P,A)$ with its
internal grading. For a finite graded free abelian
group $U$ use $U^\vee=\Hom_\Z(U,\Z)$, with degrees
negated and the transposed action of the variables.
Our shift is $P(d)_j=P_{d+j}$.

\begin{prop}\label{p:cuts}
There is a graded equivariant isomorphism
\[
 U_b(\col)^\vee(s)
       \simeq N_{\one}^*\Big/
           \sum_{|\pi|=2} u_{\one\pi}^* N_\pi^* .
\]
\end{prop}
\begin{proof}
Write $C$ for \eqref{e:chain} and $U=H^s(C)$. In
$\Hom_A(C,A)$ use homological indices, with $(C^i)^*$ in
degree $i$. Its zeroth homology is the displayed quotient.
Indeed the differential into $N_{\one}^*$ uses every proper
refinement, and each map factors through a two-block partition.
For $r=1$ the sum is empty. We give a direct duality argument
to identify the quotient, including its grading.

Choose $L\ge1$ large enough that $y_j^L U=0$ for each $j$.
Multiplication by $y_j^L$ is null-homotopic on $C$. At $C^s$
its image is in the previous image, so lift it across the last
differential by freeness. Subtract the corresponding homotopy
boundary. The remaining chain map vanishes in degree $s$, so in
degree $s-1$ it takes values in cycles. Repeat using exactness
below $s$. The lifts may be taken homogeneous of degree $L$.
In particular $y_j^L$ kills the homology of $\Hom_A(C,B)$
for any $A$-module $B$.

Set $B_k=A/(y_1^L,\ldots,y_k^L)$ and write
$D_i(k)=H_i\Hom_A(C,B_k)$. For $0\le k<s$ use
\[
       0\longrightarrow B_k\xrightarrow{\,y_{k+1}^L\,}B_k
                       \longrightarrow B_{k+1}\longrightarrow0 ,
\]
exact since $y_{k+1}$ is a fresh variable. Applying $\Hom_A(C,-)$
and using the preceding annihilation gives short exact sequences
with internal grading temporarily suppressed,
\[
    0\longrightarrow D_{i+1}(k)\longrightarrow D_{i+1}(k+1)
       \xrightarrow{\partial} D_i(k)\longrightarrow0 .
\]
Descending induction on $i$ gives $D_i(k)=0$ for $i>k$,
starting above $s$. At $i=k$ the connecting map is therefore an
isomorphism. It lowers internal degree by $L$ since it divides a
boundary by $y_{k+1}^L$. Inverting these maps gives a natural
isomorphism of degree $sL$,
\[
      D_0(0)\longrightarrow D_s(s)=\Hom_A(U,B_s).
\]

Finally let $\omega=(L-1,\ldots,L-1)$. Taking the coefficient of
$y^\omega$ identifies $\Hom_A(U,B_s)$ with $\Hom_\Z(U,\Z)$.
For a functional $f$ the inverse sends $v\in U$ to
\[
       \sum_{0\le a\le\omega} y^a f(y^{\omega-a}v).
\]
This is $A$-linear since $y_j^L U=0$. Testing the top coefficient
after multiplication by $y^{\omega-a}$ proves uniqueness. Taking
that coefficient lowers degree by $s(L-1)$. The total change is
$s$, giving precisely the stated shift. The coefficient pairing
intertwines multiplication with its transpose. All maps on homology
commute with the contragredient group actions, since the connecting
maps and the coefficient pairing are natural.
\end{proof}

\subsection{The graded pieces at tableaux}

For a standard filling $w$ (a valid permutation) put
$h_{ad}=\inv_{ad}(w)-b_{ad}$ for $a<d$ and
$H=\sum_{a<d}h_{ad}$. On $[r]$ draw $h_{ad}$ edges
between the colors of $a,d$, allowing parallel edges
and loops. Denote the result by $G_w$. For a nontrivial
cut $D|D^c$ write
\[
       p_D=\prod_{\substack{e=ij\text{ in }G_w\\
                               e\text{ crosses }D|D^c}}
                          (y_i-y_j),
               \qquad I_w=(p_D:\varnothing\ne D\subsetneq[r]).
\]
An empty product is $1$. Orientations affect only signs.
For a connected graph on at least two vertices this is the
central cut ideal of the nonloop edge vectors in reduced
coordinates, as in \cite[Section 3]{HR}. Indeed a set of edges
whose removal lowers rank contains a full cut. Conversely removing
any full cut lowers rank. We use the integral ideal displayed
above throughout.

\begin{thm}\label{t:cutwords}
As a graded $A$-module, $U_b(\col)^\vee$ has a finite filtration
with pieces
\[
                       (A/I_w)(H-s)
\]
indexed by standard fillings. Each nonzero piece is
finite free over $\Z$. Over $\C$, for any weak composition $\mu$, the dual of the
Young invariants has the analogous filtration over $A\otimes_\Z\C$,
with valid words of content $\mu$ in place of permutations.
\end{thm}
\begin{proof}
Filter the diagram by the spans of tails of the ordered
bases of Lemma~\ref{l:division}. These are preserved because
all restriction matrices are lower triangular. Each successive
quotient has one generator at every partition, of
degree the total number of edges of $G_w$ internal
to the blocks of that partition. Its restriction
maps are multiplication, up to signs, by the differences
for newly separated edges. This one-generator diagram
itself satisfies the exactness criterion and the argument
of Proposition~\ref{p:flat} over $\Z$. Thus the associated
complexes have cohomology only at the top.
The long exact sequences give a filtration on
cohomology with these top groups as quotients.
Dualize and apply Proposition~\ref{p:cuts} to each
quotient. At $\one$ the generator has degree $H$, and
the two-block maps give precisely the products $p_D$.
The shift of $N_{\one}^*$ is $H$, from which
one subtracts $s$ by Proposition~\ref{p:cuts}. In characteristic
zero, the averaging idempotent splits the Young invariants before
base change. They can thus be computed by the word bases of
Theorem~\ref{t:image} and their triangular maps after base change.
Taking these invariants also commutes with cohomology by exactness.
The filtration need not respect the full group.
\end{proof}

\begin{rem}
One can read this filtration directly in the presentation. Suppose a
relation $(d^0)^*b$ is supported on rows through $i$. Restricted to
the tail of rows after $i$, $b$ is a cycle in homological degree one
of the dual complex. The same duality proof for this tail gives
$D_1(0)=0$ there. Lift a preimage from the tail, extending its
coordinates by zero, and subtract its boundary from $b$. The result
has no tail coordinates. Thus in row $i$ the relation lies in the
ideal generated by the diagonal restriction entries, exactly $I_w$.
Conversely each two-block row gives the corresponding generator
of $I_w$ modulo earlier rows.
\end{rem}

\subsection{Graph enumeration}
The Hilbert series of the corresponding
piece of $U_b(\col)$ is
\begin{equation}\label{e:tree}
         \sum_{\substack{J\subseteq E(G_w)\\
                  ([r],J)\text{ connected}}} (q-1)^{|J|-s}.
\end{equation}
Indeed, in the alternating numerator for that piece
expand each internal edge weight as $1+(q-1)$.
For a fixed $J$ the sum of M\"obius numbers over partitions
coarser than its component partition vanishes unless
$J$ is connected, when it equals one. Formula~\eqref{e:tree}
is the evaluation $T_{G_w}(1,q)$ for connected $G_w$.
Thus for $d\ge0$ the coefficient of $q^d$ is the rank of
$(A/I_w)_{H-s-d}$, with negative degrees understood as zero.
For the corresponding choices of shifts this realizes the graph
counts in \cite[Theorem 1.3]{D2} and \cite[Theorem 23]{DK}. The polynomial vanishes on a disconnected
graph. At $q=1$ it counts spanning trees, since those are exactly the
connected spanning subgraphs with $s$ edges. For a connected graph
the full edge set contributes the unique term of degree $H-s$,
with leading coefficient one. These statements include the one-vertex
case with loops.

% --- section checks
\Needspace{14\baselineskip}
\section{Examples and checks}\label{s:checks}

\subsection{Three colors}

Consider three single boxes of different colors with
all pairs attacking. Here the polynomial ring after
\eqref{e:special} has two variables. The terms of
\eqref{e:chain} have ranks $6,24,18$. Each summand has rank six.
There are four chains of length one ending at the top, including
the direct step from the discrete partition, and three of length
two.
If $G_j$ denotes the complete graph function on $j$
boxes, the characteristic is
\[
       \frac{G_3-3G_2G_1+2G_1^3}{(q-1)^2}
                   =(q+2)s_{111}+s_{21}.
\]
Indeed $G_2=s_2+qs_{11}$ and
$G_3=s_3+(q+q^2)s_{21}+q^3s_{111}$.
The three chains of length two and the direct step together
produce the coefficient $3-1=2$ of $G_1^3$.

\subsection{A square and a single box}

Let the two diagrams be the ordinary square $(2,2)$
and a single box, with different colors. Write the
square with bottom row $a,b$ and top row $c,d$.
Write $x$ for the last box. The external inversion
number is
\[
   [a>x]+[d>x]+[x>b]=1+[x<a]+[b<x<d].
\]
Here $b<d$ and $a\le b$. In the split graph the
two columns of the square have a path on four vertices,
so we first divide by one internal difference. The
maximum external shift is also one.

At this shift, the full two-diagram polynomial is
$s_{32}+q s_{221}$. Indeed it is Schur positive by
the one-color case and at $q=1$ it is
$s_{22}s_1=s_{32}+s_{221}$. The two inequalities $x<a$ and $b<x<d$ are exclusive. Either
one requires three distinct letters, using $a<c$ in the first
case. It occurs, for example,
at $a=b=1,c=x=2,d=3$. This determines the two
coefficients. With different colors the cumulants are
therefore
\[
       \kappa_2(F_1)=s_{221},\qquad
       \kappa_2(F_0)=s_{32}+(1+q)s_{221}.
\]
The difference is the one-color answer, in agreement
with Theorem~\ref{t:shift}. This example requires both
the internal and external divisions.

\subsection{A Macdonald example}

For $\lambda^1=(1,1)$ and $\lambda^2=\lambda^3=(1)$
the result is
\[
       s_{31}+s_{22}+(2+q+t)s_{211}
                                  + t(2+q)s_{1111}.
\]
To check this directly, denote the entries in the bottom row
by $a,b,c$ and the entry above $a$ by $u$. All attacks are in the
bottom row. The graph of strict inversions of $abc$ contributes
zero for fewer than two inversions, one for two, and $q+2$ for
three by \eqref{e:tree}. Multiply this by $t^{[u>a]}$.
Summing over the distinct arrangements of each multiset gives
\[
\begin{array}{c|ccccc}
  \text{content}&4&31&22&211&1111\\ \hline
  {[t^0]}&0&1&2&5+q&11+3q\\
  {[t^1]}&0&0&0&1&5+q
\end{array}
\]
and \eqref{e:bialt} gives the displayed answer. The two rows
correspond to the two ribbon tuples.

\subsection{Finite checks}

The spline check imposes the congruences by setting $t_i=t_j$
and computes the alternating image by elimination. Substituting
$t_i=z_a+k_A h$ in column $A$ of diagram $a$, with distinct small
integers $k_A$, recovers the divided value up to a nonzero scalar
as the coefficient of $h^{\deg D_{\rm int}}$. For two diagrams
one can thus test inclusions after the external division.

We also compared the HHL filling and ribbon sums, checked the two
triangularities after the plethystic substitutions $X(1-q)$ and
$X(1-t)$, and compared ranks for the one-generator complexes with
the cut ideals and \eqref{e:tree}. The HHL
comparison covered 108 tuples of partitions of total size at
most seven and 468 ribbon choices. The graph comparisons used
88 multigraphs over each of $\mathbb F_2,\mathbb F_3,\mathbb F_{101}$.

\subsection{Formal verification}

A Lean formalization uses finite alphabets and identifies the
monomial coefficients in each degree with Young invariant dimensions.
It proves the polynomial identities before and after division by
$(q-1)^{r-1}$, the bialternant expansion and nonnegativity, and
compatibility on setting the last letter to zero. It also treats the
integral model, the shift sequence, the cube with forest directions
first, and the cut presentation and its graded pieces.
For Macdonald polynomials the formal input is the filling side
of \eqref{e:hhl}. Its identification with the classical polynomials,
the plethystic change of normalization and the standard interpretation
of \eqref{e:young} as the Frobenius characteristic are separate
from the formal verification.

% --- section determinant
\appendix
\section{From Young invariants to Schur coefficients}\label{s:determinant}

We give a direct argument for the representation-theoretic step.
The signed sum of Young permutation characters is classical. We check
its norm and sign together, by an involution that changes just two
entries of a matrix. All dimensions in this appendix are over a field
$K$ of characteristic zero.

\subsection{The determinant convention}
Use $l$ variables, put $\delta_i=l-i$ for $1\le i\le l$, and take
\[
   \Delta=\det(X_j^{\delta_i})_{i,j=1}^l,\qquad
   A_\lambda=\det(X_j^{\lambda_i+\delta_i})_{i,j=1}^l,\qquad
   s_\lambda=A_\lambda/\Delta .
\]
A partition is padded by final zero parts. Both determinants use
descending exponents, so the coefficient of $X^\delta$ in $\Delta$
is $+1$. The quotient is an integral polynomial. Indeed, identifying
any two variables kills $A_\lambda$, and the corresponding prime
differences are pairwise nonassociate and have product $\Delta$
with the orientations $X_i-X_j$ for $i<j$.

For a symmetric polynomial $F$ over a characteristic-zero domain,
\begin{equation}\label{e:bialt}
        [s_\lambda]F=[X^{\lambda+\delta}]\Delta F .
\end{equation}
In fact, in an alternating polynomial the monomials with a repeated
exponent have zero coefficient and each remaining orbit has a unique
strictly decreasing exponent vector. Such a vector is $\lambda+\delta$.
The signed orbit sum is $A_\lambda$, proving reconstruction and
uniqueness. For stability set $X_{l+1}=0$. Expanding the larger
$\Delta$ down its last column gives $X_1\cdots X_l$ times the
smaller $\Delta$. This cancels the extra one in each of the first
$l$ shifted exponents for $(\lambda,0)$ in \eqref{e:bialt}.
This works also for $l=0$.

\subsection{The signed permutation modules}
Fix $\lambda\vdash n$ of length at most $l$. For $\sigma\in\fS_l$ use
the inventory
\[
      r_i(\sigma)=\lambda_i+\sigma(i)-i .
\]
Let $Y_\sigma$ be the permutation module on words of this inventory,
zero if any entry is negative. Positions carry the $\fS_n$-action.
Let $Y_+$ and $Y_-$ be their direct sums over even and odd $\sigma$,
respectively. Write
$\langle U,V\rangle=\dim_K\Hom_{\fS_n}(U,V)$ and extend by
additivity to differences. An equivariant map from a transitive
permutation module is determined by the image of one basis element,
which can be any vector fixed by its stabilizer. Since the term indexed
by $\sigma$ in $\Delta$ is
$\sgn(\sigma)\prod_i X_i^{\delta_{\sigma(i)}}$, we obtain
\begin{equation}\label{e:virtual}
 [s_\lambda]\Ch_l V=\langle Y_+-Y_-,V\rangle .
\end{equation}
Here the permutation assigns a row of the determinant to each column.
In particular the shifted multiplicities in this formula involve
$\sigma(i)-i$.

\begin{lem}\label{l:matrixcancel}
For each $\tau\in\fS_l$ one has
$\langle Y_+-Y_-,Y_\tau\rangle=[\tau=\id]$.
\end{lem}
\begin{proof}
A matrix intertwining two permutation modules is constant on
simultaneous orbits of pairs of words. The orbits correspond exactly
to nonnegative integer matrices $M=(m_{ij})$ with row sums
$r_i(\sigma)$ and column sums $r_j(\tau)$. Indeed $m_{ij}$ counts the
positions with respective letters $i,j$, and the positions can be
matched separately for each pair. Thus we must sum $\sgn(\sigma)$
over the pairs $(\sigma,M)$ for this fixed $\tau$.

Label row $i$ by $\sigma(i)$. Find the first column $j$ containing
a positive entry in a row with label greater than $j$. Take the
largest label $k$ of a row meeting this column, say row $i$, and let
$u$ have label $k-1$. Move one unit in column $j$ from row $i$ to
row $u$, then exchange the two labels. Column sums are unchanged
and the row sums change by precisely the amounts required by the new
permutation. Both old labels were at least $j$, so neither row met an
earlier column. The largest label meeting column $j$ is still $k$,
now in row $u$. The operation therefore repeats in reverse and
changes the sign.

Suppose no such column exists. Proceed from left to right. Assume
that both permutations fix every index less than $j$ and the earlier
rows have their full mass on the diagonal. Only the row
$i=\sigma^{-1}(j)$ can now contribute in column $j$. We have $i\ge j$
and $\tau(j)\ge j$, so
\[
   \lambda_j
      \le \lambda_j+\tau(j)-j=m_{ij}
      \le \lambda_i+j-i\le \lambda_j .
\]
Equality forces $i=j$ and $\tau(j)=j$ and exhausts row $j$, even
when $\lambda_j=0$. Hence the sole possible survivor is the
diagonal matrix with both permutations equal to the identity.
It occurs for $\tau=\id$ and contributes one. The empty matrix
has the same interpretation when $l=0$.
\end{proof}

\subsection{Choosing the positive sign}
Put $Y=Y_+-Y_-$. Lemma~\ref{l:matrixcancel} gives
$\langle Y,Y_+\rangle=1$, $\langle Y,Y_-\rangle=0$ and
$\langle Y,Y\rangle=1$. To see the sign consequence without a
classification of simple modules, cancel common summands from
the two sides. Whenever an equivariant map $f:U\to W$ between
the current sides is nonzero, its image is a common nonzero summand.
Indeed, choose a linear generalized inverse $g$ with $fgf=f$ and
average $g$ over $\fS_n$. This preserves the identity and makes $g$
equivariant. The idempotents $gf$ and $fg$ now exhibit the two copies
of the image.

After finitely many cancellations write $Y=U-W$ with no maps in
either direction. The test $\langle Y,Y_+\rangle=1$ with the
\emph{original} $Y_+$ implies $U\ne0$. But
\[
          1=\dim\operatorname{End}_{\fS_n}(U)
             +\dim\operatorname{End}_{\fS_n}(W),
\]
so $W=0$. Equation~\eqref{e:virtual} is therefore a nonnegative
integer, as claimed. This applies degree by degree.

% --- section end
\end{document}